\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\ii}{\mathrm i}

\newcommand{\dd}{\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\re}{\operatorname{Re}}

\allowdisplaybreaks[1]
\date{}
\title[Simultaneous product representations]{Simultaneous product representations\\ by affine linear forms}
\hypersetup{pdftitle={Simultaneous product representations by affine linear forms},pdfauthor={Rui Hao}}
\author{Rui Hao}
\dedicatory{\upshape This is the eleventh paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
Let $L_1,\ldots,L_d$ be pairwise nonproportional primitive integral
linear polynomials of positive slope. We determine the subgroup of
positive rational vectors generated by the componentwise quotients
$L(n)/L(m)$ with both arguments in any prescribed positive tail.
Only primes dividing a slope impose restrictions. At each such prime
the coordinates with divisible slope satisfy a joint condition in
an open subgroup of the local unit group. For a block of $s$ such
coordinates at $p$, integral polynomial interpolation characterizes
this subgroup exactly when $s\le p$. For every prime $p$ we construct
$p+1$ forms for which all proper subfamilies admit the prescribed
targets and the full family does not. We prove the global criterion by
obtaining finite differences in the discrete quotient from logarithmic
correlations and then proving finite generation using short intervals.
In particular, arbitrary positive rational targets at any finite
number of distinct integer translates admit a simultaneous
representation by two lists of equal length. We also characterize the
simultaneous ratios of divisor counts at prescribed powers.
\end{abstract}
\maketitle
\newcommand{\Qr}{\Q_{>0}^{\times}}
\newcommand{\avg}{\mathbb E^{\log}}
\newcommand{\glim}{\operatorname{glim}}
\newcommand{\vL}{\mathbf L}
\newcommand{\cB}{\mathcal B}
\newcommand{\cT}{\mathcal T}
\newcommand{\cP}{\mathcal P}

\section{The representation problem}
Let $L_i(n)=A_i n+B_i$, where $A_i,B_i$ are integers with
\[
 A_i>0,\qquad (A_i,B_i)=1,\qquad
 A_i B_j-A_j B_i\ne0\quad(i\ne j).
\]
Write $\vL(n)=(L_1(n),\ldots,L_d(n))$. Fix a nonnegative integer
$S$ such that every $L_i$ is positive for $n>S$. In $(\Qr)^d$ put
\[
 \Gamma_S=\left\langle \vL(n)/\vL(m):n,m>S\right\rangle ,
\]
with componentwise operations and integer arguments. Thus a vector
$R$ belongs to $\Gamma_S$ exactly when two lists, with repetitions
allowed, satisfy
\begin{equation}\label{rep}
 R_i=\prod_{\nu=1}^N\frac{L_i(n_\nu)}{L_i(m_\nu)}
 \quad(1\le i\le d),\qquad n_\nu,m_\nu>S.
\end{equation}
Both lists are common to all coordinates. The length may depend on
the targets and on the cutoff.

For each prime $p$ let $I_p=\{i:p\mid A_i\}$. For $i\in I_p$ the
number $B_i$ is a $p$-adic unit. Put $x_i=A_i/B_i$ on this set and
define a subgroup of $(\Z_p^\times)^{I_p}$ by
\begin{equation}\label{local}
 K_p=\overline{\left\langle(1+x_i z)_{i\in I_p}:z\in\Z_p
                        \right\rangle}.
\end{equation}
The closure is in the $p$-adic topology. These are also the closed
groups generated by the quotients of the restricted tuples at two
$p$-adic arguments, since we may take the second argument to be zero.
In particular translating all the forms by the same integer leaves
the groups unchanged.

\begin{theorem}\label{main}
For every admissible $S$ and every $R\in(\Qr)^d$,
\[
 R\in\Gamma_S\quad\Longleftrightarrow\quad
 (R_i)_{i\in I_p}\in K_p\text{ for every }p\mid A_1\cdots A_d .
\]
Each $K_p$ is open in the indicated unit group. Membership reduces to
zero valuations in the specified coordinates and a finite set of
congruences. The quotient is isomorphic to
\begin{equation}\label{structure}
 \Z^{\,\sum_p |I_p|}\ \oplus\
 \bigoplus_{p\mid A_1\cdots A_d}(\Z_p^\times)^{I_p}/K_p .
\end{equation}
\end{theorem}

\begin{corollary}\label{translates}
For distinct integer shifts $h_i$ the forms $n+h_i$ represent every
positive rational vector by \eqref{rep}, with all arguments arbitrarily
large.
\end{corollary}
\begin{proof}
All slopes equal one, so the list of conditions is empty.
\end{proof}

\begin{corollary}\label{rational}
Let $W(n)=\prod_{i=1}^b(n+h_i)^{e_i}$ for distinct integer $h_i$
and integers $e_i$ with positive greatest common divisor $g$.
For distinct integers $t_1,\ldots,t_k$ the simultaneous values
\[
 \left(\prod_{\nu=1}^N\frac{W(n_\nu+t_j)}{W(m_\nu+t_j)}\right)_{j=1}^k
\]
range over all tuples of positive rational $g$th powers when both
lists are restricted to any sufficiently far tail.
\end{corollary}
\begin{proof}
Divide the exponents by $g$ and take the positive $g$th roots of
the targets. For the resulting primitive exponent vector form the
Laurent polynomial $P(X)=\sum_i(e_i/g) X^{h_i}$. Use the coefficients
of $X^{t_j}P(X)$ as rows of an integer matrix indexed by the union
of the translates $t_j+h_i$. Modulo each prime the rows are independent,
since $P$ stays nonzero and the Laurent polynomial ring is a domain.
The Smith invariant factors are all one. An integral right inverse
therefore prescribes a positive rational target for each distinct
translate by taking products of integral powers of the given targets.
Apply Corollary~\ref{translates} once to this union of translates.
Necessity follows directly by taking out the common power.
\end{proof}

\subsection{Interpolation and a sharp threshold}
For a prime $p$ with $s=|I_p|\ge1$, write
$x=(x_i)_{i\in I_p}$ and regard $\Z_p$ as the diagonal subring of
$\Z_p^s$. Set
\[
 \mathcal A=\Z_p[x],\qquad U_p=1+x\mathcal A.
\]
Thus $u\in U_p$ exactly when some polynomial $P\in\Z_p[T]$ of degree
less than $s$ satisfies
\[
 u_i=1+x_iP(x_i)\qquad(i\in I_p).
\]
This amounts to checking the integrality of the coefficients of the
unique interpolant through the points $(x_i,(u_i-1)/x_i)$.

\begin{theorem}\label{interp}
Put $b=v_p((s-1)!)$. Then
\[
 1+p^{2b+1}x\mathcal A\ \subseteq\ K_p\ \subseteq\ U_p,
 \qquad K_p=U_p \quad\Longleftrightarrow\quad s\le p .
\]
For $s>p$, the image of $K_p$ in $U_p/(1+px\mathcal A)$ already
has index at least $p$.
\end{theorem}

\begin{corollary}\label{proper}
For every prime $p$ there are $p+1$ forms and a target for which
each proper subfamily admits a simultaneous representation on every
positive tail, but the full family admits none.
\end{corollary}

\subsection{Relation to earlier work}
Elliott \cite[p.~405]{El} simultaneously represented two positive
integers by signed products of $W(n)$ and $W(n+t)$ for primitive
exponents and nonnegative shifts. Corollary~\ref{rational} allows
arbitrarily many translates, with the same number of factors on
each side and a prescribed lower bound on the arguments. The
harmonic analysis of subgroups of the positive rationals generated
by ratios of two affine forms was developed by Elliott and Kish
\cite{EK,EK2}. Their later paper also treats a simultaneous
two-dimensional representation. Theorem~\ref{main} treats arbitrary
finite families of forms, allows repeated parameters and computes
all joint local restrictions.

The proof uses three results about multiplicative functions.
Tao and Ter\"av\"ainen's periodic approximation theorem \cite{TT}
yields a finite difference identity in the quotient. A uniform
step for all characters lets us integrate before we know that
the quotient is finitely generated. The short interval theorem
of Matom\"aki and Radziwi\l\l\ \cite{MR} then forces finite generation.
Finally the two-point theorem of Klurman, Mangerel and Ter\"av\"ainen
\cite{KMT} turns the resulting finite-order characters into local
characters. The proof gives no useful bound for the length in
\eqref{rep}.

\section{Local interpolation and joint restrictions}
Necessity in Theorem~\ref{main} follows by taking the two integer
arguments in the definition of $K_p$.

\begin{proof}[Proof of Theorem~\ref{interp}]
The $x_i$ are distinct nonzero elements of $p\Z_p$. Evaluation gives
\[
 \mathcal A\simeq\Z_p[T]\Big/\left(\prod_{i\in I_p}(T-x_i)\right).
\]
Indeed, division by the monic polynomial leaves a remainder of degree
less than $s$, which vanishes at all the nodes only if it is zero.
In particular $x^s\in p\mathcal A$, so geometric series converge for
elements of $x\mathcal A$. This makes $U_p$ a group. It is compact
and contains all the generators of $K_p$.

\smallskip\noindent\emph{Lifting.}
Use the basis $1,x,\ldots,x^{s-1}$ of $\mathcal A$.
Consider the polynomial map $F:\Z_p^s\to\mathcal A$ given by
\[
 F(z)=\left.\frac{\prod_{j=0}^{s-1}(1+Tz_j)-1}{T}\right|_{T=x}.
\]
At $a=(0,1,\ldots,s-1)$ its derivative $J$ has columns given by
$P_i(T)=\prod_{0\le j<s,\,j\ne i}(1+jT)$ for $0\le i<s$.
For $C(T)=\sum_i w_iP_i(T)$ put $C^*(Y)=Y^{s-1}C(-1/Y)$.
Then
\[
 C^*(i)=w_i(-1)^{s-1-i}i!(s-1-i)! .
\]
The evaluation is valid also at $i=0$. Hence $J$ is invertible over
$\Q_p$, and $p^bJ^{-1}$ has integral entries since each
$i!(s-1-i)!$ divides $(s-1)!$.

Write
\[
 F(a+p^{b+1}v)=F(a)+p^{b+1}Jv+p^{2b+2}E(v)
\]
with $E$ an integral polynomial map. For every $y\in\mathcal A$ the
map $v\mapsto p^bJ^{-1}(y-pE(v))$ is a strict contraction of
$\Z_p^s$ in the maximum norm. Its fixed point gives the value
$F(a)+p^{2b+1}y$. Dividing the corresponding product by $1+xF(a)$,
a unit of $\mathcal A$, proves the first inclusion.

\smallskip\noindent\emph{Reduction.}
Multiplication by $x$ is injective, so $x,\ldots,x^s$ form a basis
of $x\mathcal A$. Since $x^{s+1}\in px\mathcal A$, sending $x^j$ to
$T^j$ on the nonconstant terms identifies
\[
 U_p/(1+px\mathcal A)\simeq
 V_s=\{1+c_1T+\cdots+c_sT^s:c_i\in\mathbb F_p\}
 \quad\text{under multiplication modulo }T^{s+1}.
\]
The image of $K_p$ is generated by $1+zT$ for $z\in\mathbb F_p^\times$.

For $s<p$, the truncated logarithm identifies $V_s$ with the
additive space $T\mathbb F_p[T]/(T^{s+1})$. The logarithms of the
generators have coordinates $((-1)^{j-1}z^j/j)_{1\le j\le s}$.
Any $s$ distinct nonzero values of $z$ give a basis by the Vandermonde
determinant. For $s=p$, reduction to $V_{p-1}$ is surjective on the
generated subgroup and $(1+T)^p=1+T^p$ generates the kernel.
In both cases $b=0$, so lifting gives $K_p=U_p$.

For $s>p$ project to $V_{p+1}$. The $p$th powers of the $p-1$
generators all lie in the order-$p$ subgroup $1+\mathbb F_pT^p$.
Reducing the exponents modulo $p$ bounds the image size by
$p^{p-1}p=p^p$. Projection to $V_p$ is onto, so this size is exact.
In particular the image in $V_{p+1}$ maps bijectively to $V_p$
and misses $1+T^{p+1}$. This proves the index bound.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{proper}]
Take $L_i(n)=1+p^in$ and $R_i=1+(p^i)^{p+1}$ for $1\le i\le p+1$.
The only prime to check is $p$. The vector lies in $U_p$, with
interpolating polynomial $T^p$, and its image $1+T^{p+1}$ is
excluded by the preceding proof. On any proper nonempty subfamily
the same values still lie in the corresponding $U_p$. Theorem~\ref{interp}
gives membership in $K_p$ there, so Theorem~\ref{main} gives the
representations.
\end{proof}

\begin{lemma}\label{open}
Each nonempty block in \eqref{local} contains $(1+p^a\Z_p)^{I_p}$
for
\[
 a=2b+1+\max_{i\in I_p} v_p\left(x_i
             \prod_{\substack{j\in I_p\\ j\ne i}}(x_i-x_j)\right).
\]
\end{lemma}
\begin{proof}
For $u_i\in1+p^a\Z_p$, Lagrange interpolation of
$(u_i-1)/x_i$ at $x_i$ gives a polynomial with coefficients in
$p^{2b+1}\Z_p$ by the displayed bound on the denominators.
Theorem~\ref{interp} now applies. Modulo $p^a$ the group is generated
by the tuples in \eqref{local} for $z\bmod p^a$.
\end{proof}

\begin{example}\label{ex}
For $L_1(n)=3n+1$ and $L_2(n)=6n+1$, write $R=(u,v)$.
At $2$ the second coordinate alone occurs and ranges over all units.
At $3$ the interpolant is integral precisely when
$(u-1)/3$ and $(v-1)/6$ belong to $\Z_3$ and agree modulo $3$.
Thus the conditions are $v\in\Z_2^\times$ and
\[
 u\in1+3\Z_3,\qquad v\equiv u^2\pmod{9\Z_3}.
\]
The pair $(4,1)$ fails the joint test although each coordinate is
separately admissible. The lists $(1,23)$ and $(3,9)$ give
$(1,973/1045)$. At the three translates $n,n+1,n+2$ the lists
$(2,7,9)$ and $(3,3,14)$ give $(1,1,99/100)$.
\end{example}

\begin{example}\label{three}
For $2n+1,4n+1,6n+1$ consider the target $(9,65,217)$.
Every generated triple $(u,v,w)$ satisfies $u^3w\equiv v^3\bmod32$, since
\[
 (1+2n)^3(1+6n)-(1+4n)^3=16n^3(1+3n)\equiv0\pmod{32}
\]
and all three entries are odd. The target gives $17$ and $1$ modulo
$32$. Yet every pair passes the test at $2$ by Theorem~\ref{interp},
since the entire triple has the form $1+x^3$ for $x=(2,4,6)$.
The only other condition is $217\equiv1\bmod3$ on the last
coordinate. Thus every pair is attainable.
\end{example}

\subsection{A consequence for divisor counts}
Write $\tau(n)$ for the number of positive divisors of $n$. Part~2
of this series \cite{Hao} describes the Zariski closure of joint
divisor counts on valuation strata. For powers, we can specify the
individual rational points attained by ratios.

\begin{corollary}\label{divisor}
Let $k_1,\ldots,k_d$ be distinct positive integers. The vectors
\[
 \left(\frac{\tau(X^{k_i})}{\tau(Y^{k_i})}\right)_{i=1}^d,
 \qquad X,Y\in\N,
\]
are exactly the targets in Theorem~\ref{main} for $L_i(n)=1+k_i n$.
The set stays the same if $X,Y$ must be coprime with equally many
distinct prime divisors and all their prime factors and positive
exponents must exceed any prescribed bound. It is Zariski dense in
$(\C^\times)^d$.
\end{corollary}
\begin{proof}
The formula $\tau(X^k)=\prod_{p^e\parallel X,\,e\ge1}(1+ke)$ gives the
necessity of the local conditions, padding the shorter exponent
list with zeros. Conversely, take two representing lists beyond
the bound. Assign a different prime above the bound to each entry
of the two lists and use the entries as exponents. This gives $X,Y$
as required. By Lemma~\ref{open} and Theorem~\ref{main} the set
contains $(1+M\N)^d$ for the product $M$ of the finitely many
moduli $p^a$. A polynomial vanishing on this grid is zero by
successive univariate interpolation.
\end{proof}

For instance $X=2\cdot3^8$ and $Y=5^3\cdot7^3$ give divisor counts
$100,100$ at the third power and $343,361$ at the sixth power.
Example~\ref{ex} excludes the ratio pair $(4,1)$ for these powers.

\subsection{Reduction to positive constant terms}
For sufficiency choose an integer $M>S$ and replace $n$ by $M+n'$
with $n'>0$. The new constant terms $L_i(M)$ are positive, the local
groups are unchanged and every representation on the new tail works
on the original one.
If $d=1$,
write $R_1=X/Y$ in lowest terms. The local conditions reduce to
$X\equiv Y\bmod A_1$ with $X,Y$ prime to $A_1$. Choose an arbitrarily
large positive integer $b$ with $bX\equiv bY\equiv B_1\bmod A_1$.
The two values $bX,bY$ give the desired ratio. We assume $d\ge2$
from now on.

\section{A uniform difference in the quotient}
Let $G=(\Qr)^d/\Gamma_S$ be discrete, written additively. Denote by
$F_i(x)$ the class of the vector with $x$ in position $i$ and ones
elsewhere. Put $F=\sum_i F_i$. We have
\begin{equation}\label{constant}
 F_i(xy)=F_i(x)+F_i(y),\qquad
 \sum_i F_i(A_i n+B_i)=c\quad(n>S)
\end{equation}
for a fixed $c\in G$. Write $\Delta_u f(b)=f(b+u)-f(b)$.

\begin{lemma}\label{diag}
There is a positive integer $Q$ such that $F$ on integers coprime
to $Q$ depends only on the residue class modulo $Q$.
\end{lemma}
\begin{proof}
Choose $L$ divisible by all $A_i$ and by every prime at most $2^d$.
Let $u_i=L2^{i-1}$. For $b>0$, $b\equiv1\bmod L$, the numbers
$d_I=b+\sum_{i\in I}u_i$, indexed by subsets of $\{1,\ldots,d\}$,
are pairwise coprime. Each is prime to $L$ and a difference is
$L$ times a nonzero integer of absolute value less than $2^d$.
Choose $Z$ by the Chinese remainder theorem so that
\[
 n_I=\frac{Z-\sum_{i\in I}(B_i/A_i)u_i}{d_I}
\]
are integers exceeding $S$. In the alternating sum of
\eqref{constant} the numerator of $L_j(n_I)$ is unchanged by
toggling $j$ in $I$. Those terms cancel, leaving
$\Delta_{u_1}\cdots\Delta_{u_d}F(b)=0$ from the denominators.

Take $K=L2^{d-1}$. Each $\Delta_K$ is $\Delta_{u_i}$ followed
by a sum of translations through multiples of $u_i$. Thus
$f(n)=F(1+Kn)$ satisfies $\Delta_1^d f=0$ for $n\ge0$, and
$f(n)=\sum_{j=1}^{d-1}\beta_j\binom nj$ in $G$ by the integer
difference formula. Multiplicativity gives
$f(1+(1+K)n)=f(1)+f(n)$. If the highest index is $j$, taking $j$
differences gives $((1+K)^j-1)\beta_j=0$. Multiplying the entire
identity by this integer and descending shows that
$C=\prod_{j=1}^{d-1}((1+K)^j-1)$ annihilates all the $\beta_j$.
The calculation uses only integral coefficients in the binomial
basis. For $Q=KC(d-1)!$ it follows that $F(b)=0$ for $b\equiv1\bmod Q$,
since $C$ divides $\binom nj$ when $C(d-1)!\mid n$ and $1\le j<d$.
Multiply two representatives of any unit class by the same positive
representative of the inverse class.
\end{proof}

Use the normalized logarithmic average
$\avg_{n\le X}a(n)=(\sum_{n\le X}a(n)/n)/(\sum_{n\le X}1/n)$.
A set is logarithmically null if its indicator has logarithmic
average tending to zero. Fixed translations change the average of
a bounded sequence by $o(1)$, by summing the differences of the weights.

\begin{proposition}\label{diff}
Put $r=d-1$. There is a common positive multiple $H$ of the $A_i$
such that for each $j$
\begin{equation}\label{difference}
 (\Delta_H^r F_j)(A_j n+B_j)=0\quad\text{in }G
\end{equation}
outside a logarithmically null set of $n$.
\end{proposition}
\begin{proof}
For a character $\rho$ of $G$ with values in the unit circle put
$g_i(n)=\rho(F_i(n))$. By Lemma~\ref{diag}, on integers prime to
$Q$ the product $\prod_i g_i(n)$ is a Dirichlet character $\chi(n)$
modulo $Q$. For any sequence $X_m\to\infty$ and a generalized limit
on bounded sequences put
\[
 f(b)=\glim_m\avg_{n\le X_m}\prod_i g_i(A_i n+B_i b),
 \qquad b\in\N.
\]
We use \cite[Theorem A.1(iii)]{TT} with the averaging parameter
$\omega_m=X_m$ and, if necessary, a constant extra function with
shift zero. Its weak pretence hypothesis holds since the product
agrees with $\chi$ outside the primes dividing $Q$ at prime arguments.
For any $\eps>0$ there is a periodic function $\phi$ of period $q$
with $\|f-\phi\|_\infty<\eps$ and
\[
 \phi(b)=\phi(1)\chi(b)\qquad ((b,qQ\textstyle\prod_i A_i)=1).
\]
Also $f(1)=\rho(c)$ by \eqref{constant}.

Choose $H$ in advance so that, for every pair $i\ne j$,
\[
 h_i=\frac H{A_i B_j-A_j B_i}
 \quad\text{is an integral multiple of}\quad
 Q\prod_k A_k\prod_{p\le 2^r}p ,
\]
where $j$ is the target coordinate and $p$ ranges over primes.
We may also require every $A_i\mid H$. The signs of the $h_i$
are immaterial. For $I\subseteq\{1,\ldots,d\}\setminus\{j\}$ put
\[
 b_I=b+\sum_{i\in I} A_i h_i,\qquad
 n_I=n-\sum_{i\in I} B_i h_i.
\]
Choose $b$ so that all $b_I$ are positive, congruent to $1$ modulo
$Q\prod_i A_i$ and coprime to $q$. Require $b\equiv1$ modulo the
displayed common divisor of the $h_i$. At any remaining prime
$p\mid q$ at most $2^r<p$ classes are forbidden. The Chinese
remainder theorem gives the choice, which may depend on $\rho$
and $\eps$.

Write $U_I(n)=\prod_k g_k(A_k n_I+B_k b_I)$, assigning unit values
at finitely many inadmissible inputs. As $|f(b_I)-\rho(c)|<2\eps$,
translation invariance and the identity $|u-v|^2=2-2\re(u\bar v)$
on the unit circle give
\[
 \glim_m\avg_{n\le X_m}|U_I(n)-\rho(c)|^2\le4\eps.
\]
Multiply the $U_I$ with exponents $(-1)^{r-|I|}$. Each coordinate
$i\ne j$ cancels, since toggling $i$ leaves its argument fixed.
The $j$th argument is $A_j n+B_j b+|I|H$. The constant factors
$\rho(c)$ cancel as well. By the triangle and Cauchy--Schwarz
inequalities the limiting mean square distance of the product from
one is at most $4^{r+1}\eps$. One last fixed translation removes
$B_j(b-1)$ since $A_j\mid b-1$.

We have obtained this estimate for $\rho(W(n))$ with
$W(n)=(\Delta_H^r F_j)(A_j n+B_j)$ independent of $\eps$ and $\rho$.
Let $\eps$ tend to zero. Since the original sequence of cutoffs
was arbitrary, the ordinary limit of
$\avg_{n\le X}|\rho(W(n))-1|^2$ is zero. Otherwise a sequence
bounded away from zero would give a contradiction. Integrate over
the compact dual $\widehat G$ with Haar probability measure.
Bounded convergence applies, and
\[
 \int_{\widehat G}|\rho(w)-1|^2\,\dd\rho=2\ind_{\{w\ne0\}}.
\]
Indeed, for a nonzero element one can extend a nontrivial value
on its cyclic subgroup to a character of $G$, adjoining the countably
many generators in succession and taking roots on the circle as
needed. Haar invariance gives the orthogonality identity. This proves
\eqref{difference}.
\end{proof}

\section{Finite generation}
The logarithmically exceptional inputs in \eqref{difference} depend on
the forms. The step and the exceptional sets can be kept fixed when
passing to quotients by small prime generators.

\begin{proposition}\label{finite}
The group $G$ is finitely generated.
\end{proposition}
\begin{proof}
Let $G_P$ be the subgroup generated by the $F_i(p)$ for primes $p\le P$
and all $i$. For fixed $j$ put $A=A_j$, $B=B_j$ and
\[
 \cB=\{p\text{ prime}:F_j(p)\notin G_P\}.
\]
We first prove $\sum_{p\in\cB}1/p<\infty$ for large $P$.

\subsection*{Single occurrences}
Suppose the sum diverges along an unbounded sequence of $P$.
Choose $0<\delta<1/(10^4 A r H)$ and let $X$ be the first cutoff
at which the sum reaches $\delta$. Then $X>P$ and the overshoot
is at most $1/P$. For any power of two
$Y\in[X^{1+\delta},X^{1+2\delta}]$, Mertens' theorem gives, uniformly,
\begin{equation}\label{mass}
 \sum_{\substack{p\in\cB\\p\le4AY}}\frac1p
 \le \delta+1/P+\log(1+2\delta)+o(1)<4\delta .
\end{equation}
For $Y\le n<2Y$, put $m=An+B$. The number of incidences $p\mid m$
with $p\le X$ in $\cB$ is at least $\delta Y-X$ for $P>A$.
Discard all $m$ having more than one distinct prime of $\cB$ and
those with a repeated occurrence of their only such prime. By
counting pairs and squares up to $3AY$ the loss in incidences is at most
\[
 2\sum_{\substack{p<p'\\p,p'\in\cB}}
       \left\lfloor\frac{3AY}{pp'}\right\rfloor+
 \sum_{p\in\cB}\left\lfloor\frac{3AY}{p^2}\right\rfloor
 \le 3AY\big((4\delta)^2+1/P\big).
\]
At least $\delta Y/2$ of the $m$ therefore have exactly one such
prime, to exponent one. For each, $F_j(m)\notin G_P$.

\subsection*{Short intervals}
Fix a large integer $h\ge2r$. For some $Y$ in the above range fewer
than $\delta Y/8$ of the $n$ fail \eqref{difference} at one of the
arguments $n+kH/A$, $0\le k<h$. Otherwise the logarithmic mass of
this fixed exceptional union on the disjoint dyadic intervals is
at least $\delta/16$ times their number,
$\delta\log X/\log 2+O(1)$, contradicting logarithmic nullity.
Here $h$ is fixed before $P$ tends to infinity.

Thus at least $3\delta Y/8$ distinct starts $m$ have nonzero initial
value in the sequence $F_j(m+kH)\bmod G_P$ and satisfy the difference
recurrence for the next $h$ steps. No $r$ consecutive terms among the
first $h$ can all vanish, by solving the recurrence backwards with
coefficient $(-1)^r$. Each nonzero term requires a prime of $\cB$.
Consequently at least $\lfloor h/r\rfloor$ integers in $[m,m+hH)$
have a prime factor in $\cB$.

Apply Matom\"aki and Radziwi\l\l\ \cite[Theorem~1]{MR} to the
multiplicative indicator $f_{\cB}$ of integers free of such factors.
For $\eta,\alpha>0$, every sufficiently large fixed $L_0$, and
sufficiently large $U$, their theorem gives
\[
 \left|\frac1{L_0}\sum_{m\le l<m+L_0}f_{\cB}(l)
       -\frac1U\sum_{U\le l<2U} f_{\cB}(l)\right|\le\eta
\]
outside at most $\alpha U$ integer starts in $[U,2U)$, uniformly
in the function. Adjusting the endpoints costs $O(1/L_0+1/U)$.
Take $U=AY$, $L_0=hH$, $\eta=1/(8rH)$, $\alpha=\delta/(8A)$,
choosing $h$ sufficiently large. The long mean is at least $1-8\delta$
by \eqref{mass}, while each of the indicated short means is at most
$1-1/(2rH)$. At most $B+1$ starts exceed the permitted range.
For large $P$ this contradicts the upper bound $\delta Y/8$ on the
number of exceptional intervals.

\subsection*{Removing the remaining primes}
We use the following elementary avoidance argument here and below.
Let $\cP$ be a set of primes with convergent reciprocal sum, all larger
than $d$ and prime to all the slopes and pairwise determinants.
We can avoid every $p\in\cP$ on all $L_i(n)$, or require a chosen
$p$ to divide one specified form exactly once and none of the others,
avoiding the remaining primes. In either case we can impose any
additional fixed congruence with modulus supported outside $\cP$.
Indeed, simple distinct roots give the prescribed condition modulo
$p^2$. The positive densities for finite sieves have a uniform
positive lower bound by convergence of $\prod_{p\in\cP}(1-d/p)$.
For $n\le T$ the exclusions beyond a cutoff $N$ discard at most
\[
 dT\sum_{\substack{p>N\\p\in\cP}}1/p+d\,\pi(C T)
\]
integers, since all positive values are $O(T)$. First choose $N$
large and then $T$ large. This gives arbitrarily large admissible inputs.

Now take $P$ sufficiently large for all coordinates and for the prime
restrictions just stated. Use the union of the $d$ exceptional sets
as $\cP$. If $F_j(p)\notin G_P$, choose one input isolating that
occurrence and one avoiding the entire union. Subtraction in
\eqref{constant} modulo $G_P$ gives $F_j(p)=0\bmod G_P$,
a contradiction. Thus $G=G_P$.
\end{proof}

\section{From finite-order characters to local characters}
By Proposition~\ref{finite}, finite-order characters separate the
points of $G$. Indeed, reduce any nonzero free coordinate modulo
a suitable integer and use the usual characters on the finite part.
Fix a character $\rho$ of order $m$ and put $g_j(n)=\rho(F_j(n))$.

\begin{lemma}\label{approx}
For each $j$ there is a Dirichlet character $\psi_j$ such that
\[
 \sum_{\substack{p\ {\rm prime}\\g_j(p)\ne\psi_j(p)}}\frac1p<\infty .
\]
\end{lemma}
\begin{proof}
Take $T=mr!$ and $D=HT$. For $1\le k<r$, the binomial coefficient
$\binom Tk$ is divisible by $m$, using
$\binom Tk=(T/k)\binom{T-1}{k-1}$. Apply the difference formula on
the progression of step $H$, using \eqref{difference} at the
finitely many translates required. Outside a logarithmically null set,
\[
 g_j(A_j n+B_j+D)=g_j(A_j n+B_j).
\]
The same identity $g_j(l+D)=g_j(l)$ holds for $l$ prime to $A_j$
up to a logarithmically null set. For each unit class $v\bmod A_j$
choose $b_v>0$ with $b_v v\equiv B_j\bmod A_j$.
Starting at $b_v l$, use the preceding identity $b_v$ times and
cancel $g_j(b_v)$. Pullbacks of logarithmically null sets under
the finitely many affine maps on these progressions are logarithmically
null by comparison of the reciprocal weights.

Set $f(l)=\ind_{(l,A_j)=1} g_j(l)$. As $A_j\mid D$ we have
\[
 f(l)\overline{f(l+D)}=\ind_{(l,A_j)=1}
\]
off a logarithmically null set $E$. If $f$ were nonpretentious,
\cite[Theorem~1.2]{KMT} applied to $f,\bar f$ at shifts $1,1+D$
would give a set of cutoffs of upper logarithmic density one on
which the ordinary correlation tends to zero. But
\[
 \sum_{x\le X}\frac{\#(E\cap[1,x])}{x^2}
 \le2\sum_{\substack{l\le X\\l\in E}}\frac1l=o(\log X).
\]
Thus outside a logarithmically null set of integer cutoffs the real
part of the correlation is at least $\varphi(A_j)/(2A_j)$ for
large $x$, by excluding cutoffs with
$\#(E\cap[1,x])>x\varphi(A_j)/(8A_j)$. This is a contradiction.

Consequently for some Dirichlet character $\psi_j$ and real $t$,
\[
 \sum_p \frac{1-\re(f(p)\overline{\psi_j(p)}p^{-\ii t})}{p}<\infty .
\]
Take a common multiple $b$ of $m$ and the order of $\psi_j$.
Away from finitely many primes use $1-\re(u^b)\le b^2(1-\re u)$
for $|u|=1$. We get $\sum_p(1-\re(p^{-\ii bt}))/p<\infty$.
If $t\ne0$, replacing the denominator by $p^{1+\sigma}$ gives by
the Euler product
\[
 \log\zeta(1+\sigma)-\log|\zeta(1+\sigma+\ii bt)|+O(1)
 \longrightarrow +\infty\qquad(\sigma\downarrow0),
\]
since $\zeta$ is bounded near $1+\ii bt$. This contradicts convergence.
Now $t=0$ and the numerators take only finitely many values, proving
the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take a finite prime set $\cT$ containing all primes at most $d$ and
all prime divisors of the slopes, pairwise determinants and moduli
of the $\psi_j$. Decompose each $\psi_j$ on the units into local
characters $\psi_{j,p}$, using trivial components as needed.
For $p\in\cT$, define continuous finite-order characters on
$\Q_p^\times$ by
\[
 \lambda_{j,p}(p^k u)=\psi_{j,p}(u)
 \left(\frac{g_j(p)}
 {\prod_{q\in\cT\setminus\{p\}}\psi_{j,q}(p)}\right)^k ,
 \qquad u\in\Z_p^\times,\quad k\in\Z.
\]
On the positive rationals the product $\widetilde g_j=\prod_{p\in\cT}
\lambda_{j,p}$ agrees with $g_j$ at the primes in $\cT$ and with
$\psi_j$ at all other primes.

The union of the sets of primes where $g_j$ and $\widetilde g_j$
differ has convergent reciprocal sum by Lemma~\ref{approx}.
If there is such a prime $l$ for coordinate $j$, apply the avoidance
argument in Proposition~\ref{finite} to isolate it in $L_j(n)$
once, and avoid the entire union at a second input $n'$. At each
$p\in\cT$ impose the same sufficiently small ball on both inputs,
away from the finitely many roots of the forms, so that all the
local character values are constant there. Taking the quotient
of the two identities obtained by applying $\rho$ to
\eqref{constant} leaves $g_j(l)/\widetilde g_j(l)=1$ at the isolated
prime, a contradiction. Thus $g_j=\widetilde g_j$ everywhere.

For fixed $p\in\cT$ the function
\[
 x\longmapsto\prod_j\lambda_{j,p}(A_jx+B_j)
\]
is constant on $\Z_p$ with the roots removed. Indeed, two distinct
values would persist on two balls. Choose the same balls away from
roots at the other primes in $\cT$ and use the Chinese remainder
theorem to contradict \eqref{constant}. If $p\nmid A_j$, approach
$-B_j/A_j$ in $\Z_p$. The other factors are locally constant there,
as the roots are distinct. Thus $\lambda_{j,p}$ is constant on a
punctured ball about zero. Ratios of elements of this ball fill
$\Q_p^\times$, so the character is trivial. In the remaining coordinates
the product is continuous on all of $\Z_p$. Dividing its constant
value by the value at zero gives
\[
 \prod_{j\in I_p}\lambda_{j,p}(1+x_j z)=1\quad(z\in\Z_p).
\]
This annihilates $K_p$ by continuity. Every vector satisfying the
local conditions is therefore killed by every finite-order character
of the quotient. Separation proves sufficiency.

Finally send a vector to its valuations in each block $I_p$ and
to the classes of its unit parts, using $p$ as uniformizer. The kernel
is exactly $\Gamma_S$. For surjectivity prescribe the valuations
coordinate by coordinate, then prescribe the residual units to the
finite precisions supplied by Lemma~\ref{open} using positive integer
representatives and the Chinese remainder theorem. This proves
\eqref{structure}.
\end{proof}

\clearpage
\section*{Computational checks}
The source package includes two Python scripts and their output in
\texttt{anc/}. The script \texttt{check.py} verifies Example~\ref{ex}
and the groups modulo $3^2$ through $3^6$.
The script \texttt{check\_local.py} checks the truncated groups for
$p=2,3,5$ up to $s=p+1$, evaluates three blocks at finite precision
and verifies the divisor ratios. The proofs of the general results are independent
of these finite calculations.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on simultaneous product representations as part of the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with mathematical arguments, computational checks and preparation of the English text. The AI assistance included deriving the interpolation threshold and the examples for proper subfamilies, and relating the result to divisor counts at prescribed powers. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.


\begin{thebibliography}{9}
\bibitem{El}
P.~D.~T.~A. Elliott,
The simultaneous representation of integers by products of certain
rational functions, \emph{J. Austral. Math. Soc. Ser. A}
\textbf{35} (1983), 405--420.
\href{https://doi.org/10.1017/S1446788700027099}{doi:10.1017/S1446788700027099}.
\bibitem{EK}
P.~D.~T.~A. Elliott and J. Kish,
Harmonic analysis on the positive rationals. Determination of the group
generated by the ratios $(an+b)/(An+B)$,
\emph{Mathematika} \textbf{63} (2017), 919--943.
\href{https://doi.org/10.1112/S0025579317000304}{doi:10.1112/S0025579317000304}.
\bibitem{EK2}
P.~D.~T.~A. Elliott and J. Kish,
Harmonic analysis on the positive rationals. Computation of character
sums, \href{https://arxiv.org/abs/1906.10060}{arXiv:1906.10060} (2019).
\bibitem{Hao}
R. Hao, A rank criterion for divisor counts of polynomial values,
\href{https://hexagonmath.org/abs/2612.11072v2}{Hexagon 2612.11072v2}
(2026).
\bibitem{KMT}
O. Klurman, A.~P. Mangerel and J. Ter\"av\"ainen,
On Elliott's conjecture and applications,
\emph{Proc. Lond. Math. Soc.} \textbf{133} (2026), e70205.
\href{https://doi.org/10.1112/plms.70205}{doi:10.1112/plms.70205}.
\bibitem{MR}
K. Matom\"aki and M. Radziwi\l\l,
Multiplicative functions in short intervals, \emph{Ann. of Math.}
\textbf{183} (2016), 1015--1056.
\bibitem{TT}
T. Tao and J. Ter\"av\"ainen,
The structure of logarithmically averaged correlations of multiplicative
functions, with applications to the Chowla and Elliott conjectures,
\emph{Duke Math. J.} \textbf{168} (2019), 1977--2027.
\href{https://doi.org/10.1215/00127094-2019-0002}{doi:10.1215/00127094-2019-0002}.
See also \href{https://arxiv.org/abs/1708.02610}{arXiv:1708.02610},
Appendix A.
\end{thebibliography}
\end{document}